\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage[margin=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{enumitem,tikz,needspace}
\usetikzlibrary{arrows.meta}
\usepackage[pdfkeywords={Weinstein conjecture, Reeb dynamics, symplectization, displacement energy, hypertightness},hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,bookmarksdepth=2,
 pdfdisplaydoctitle,
 pdftitle={A Universal Four-Edge Reduction of the Weinstein Conjecture},
 pdfsubject={Displacement energy and periodic Reeb orbits in arbitrary contact dimension},
 pdfauthor={Wolfgang Schmaltz}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate,1]{label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=*,itemsep=3pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{problem}[theorem]{Open Problem}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\inj}{inj}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Hofer}[1]{\lVert #1\rVert_{\mathrm H}}
\newcommand{\Sc}{S_{\mathrm c}}
\newcommand{\tr}{\mathcal T}
\newcommand{\Def}{\mathcal D}
\newcommand{\rmin}{r_*}
\title[A universal four-edge reduction]{A Universal Four-Edge Reduction of the\\
Weinstein Conjecture}
\author[W. Schmaltz]{Wolfgang Schmaltz}
\date{22 December 2026}
\begin{document}
\begin{abstract}
Let $\phi^s$ be the Reeb flow of a contact form $\alpha$ on a
closed connected manifold of arbitrary odd dimension. For each
$y$ give both points of $(y,\phi^s y)$ the same radius $r$. As $(r,s)$
runs around a rectangle of width $w$ and height $h$, the pairs
trace four parametrized Lagrangian faces in the signed product of
two open symplectizations. If a Hamiltonian motion of cost
$E\le wh$ displaces their union, then $\alpha$ has a period at
most $h$ or a contractible traversal of period strictly between
$h$ and $E/r_*$, where $r_*$ is the least radius along the motion.
If the contact structure admits a hypertight form, the displacement
energy is $wh$ below the first period of every supporting form.

The proof uses a disk area estimate for compact Lagrangians.
If test disks approach radius zero with uniformly bounded area
below a fixed cutoff, a subsequence of projected level circles
converges after reparametrization to a contractible Reeb orbit.

Fix $0<h<d$. For a sequence of motions of cost at most $w_kh$
on rectangles of width $w_k$ and height $h$, test every input
on the four faces with output $((r',u),(r',v))$ in the chosen
radial band. If the distance from $v$ to $\phi^{s+d}u$ tends
uniformly to zero on these inputs, $\alpha$ has a periodic orbit.
We also allow heights approaching $d$ under a strict one-sided
condition. Constructing the required motions in general remains open.
\end{abstract}
\maketitle
\vspace{-1.6\baselineskip}
\tableofcontents
\vspace{-1.5\baselineskip}

\section{Introduction}\label{sec:intro}
Fix a closed connected manifold $Y^{2n-1}$ with a smooth contact
form $\alpha$, so $\alpha\wedge(\dd\alpha)^{n-1}$ never vanishes.
The positive forms supporting $\xi=\ker\alpha$ with its given
coorientation are $f\alpha$ for smooth $f>0$. Write $\phi^s$
for the flow of the Reeb field $R$, defined by
\[
                     \alpha(R)=1,\qquad \iota_R\dd\alpha=0 .
\]
The Weinstein conjecture asserts that $\phi^T y=y$ for some
$T>0$ and $y\in Y$. We impose no nondegeneracy, filling or free
homotopy hypothesis. Let $S_\alpha$ be the least positive period
and $\Sc(\alpha)$ the least period of a traversal contractible
in $Y$. We count iterates and set $\inf\varnothing=+\infty$.
A finite cover by smaller flow boxes bounds periods away from zero.
Compactness gives both minima when finite, since uniformly close
loops are freely homotopic.

\subsection{One pair, two times}
If the same point $v$ can be reached from the same $u$ at two
different Reeb times, the difference in times, taken positive, is
a period. Our aim is to produce these two descriptions by moving
\emph{pairs} of points.

Start with $(y,\phi^s y)$, where $s$ ranges in an interval
$[c,c+h]$. Suppose the motion increases the separation by a fixed
$d>h$, so its output $(u,v)$ satisfies $v=\phi^{s+d}u$.
Suppose also that this output belongs to the original family.
Then $v=\phi^{s'}u$ for some $s'\in[c,c+h]$. It follows that
\begin{equation}\label{eq:time}
 \phi^T v=v,\qquad T=d+s-s'\in[d-h,d+h].
\end{equation}
In particular $T>0$. We need no relation between $y$ and $u$.
The second reading $s'$ will come from an intersection. To see
how to force one, we first give the family a symplectic geometry.

\subsection{The four edges}\label{sec:four}
The open symplectization of $(Y,\alpha)$ is
$X=(0,\infty)\times Y$ with symplectic form $\dd(r\alpha)$.
Give each point of the pair its own copy of $X$ and reverse
the symplectic sign on the first copy. Thus
\[
 P=X^-\times X,\qquad
 \lambda=-r_0\alpha_0+r_1\alpha_1,\qquad \Omega=\dd\lambda ,
\]
where the subscripts distinguish the two projections.
For the initial pairs use a \emph{common} radius $r$ in a band
$[a,b]$ of width $w=b-a$, with $0<a<b$. Radius and separation
now vary over a rectangle. For $c\in\R$ and $h>0$ put
\begin{equation}\label{eq:rectangle}
 \begin{split}
 Q_h&=[a,b]\times[c,c+h],\\
 j(r,s,y)&=((r,y),(r,\phi^s y)),\qquad K_h=j(\partial Q_h\times Y).
 \end{split}
\end{equation}
We call $j$ the suspension map. Each point of the parameter
rectangle represents a whole copy of $Y$, one pair for every
initial point $y$. The four edges give four families of pairs,
which we call the \emph{faces} of $K_h$.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=4pt]
\item On the initial and final time faces, $s=c$ and $s=c+h$,
respectively. The two particles keep their separation while
their common radius varies from $a$ to $b$.
\item On the inner and outer radial faces, $r=a$ and $r=b$,
respectively. For each fixed $y$ the first particle stays put
while the second traces a Reeb segment of duration $h$.
\end{itemize}
At each corner the adjacent faces share a copy of $Y$. The height
$h$ is a range of Reeb times. The Hamiltonian motion of this entire
configuration has its own time parameter $0\le t\le1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
 \draw[fill=black!4,thick] (0,0) rectangle (4,2.4);
 \node[below] at (2,0) {initial $s=0$};
 \node[above=2pt] at (2,2.4) {final $s=1$};
 \node[rotate=90] at (-.38,1.2) {inner $r=a$};
 \node[rotate=-90] at (4.38,1.2) {outer $r=b$};
 \fill (0,1.8) circle(2pt) node[below right] {$A$};
 \draw[fill=white,thick] (2,2.4) circle(2.1pt) node[below=3pt] {$B$};
 \draw[->,dashed] (0.09,1.82) to[bend left=7] (1.89,2.37);
 \node at (2,.76) {$Q_1$};
 \draw[->] (5.55,1.17)--(12.18,1.17);
 \node[below] at (5.85,1.04) {$0$};
 \node[below] at (8.33,1.04) {$s'=1$};
 \node[below] at (11.43,1.04) {$s+d=9/4$};
 \foreach \x/\name in {5.85/u,8.33/v,11.43/v}{
   \fill (\x,1.17) circle(1.7pt) node[above=1pt] {$\name$};}
 \draw[<->] (8.33,2.08)--node[above] {$T=5/4$} (11.43,2.08);
 \node at (8.94,-.06) {Reeb time from $u$};
\end{tikzpicture}
\caption{The input $A=(a,3/4)$ on the inner face returns at
$B=(r',1)$ on the final face. If this return realizes the exact
shift $d=3/2$, we reach $v$ from $u$ at times $1$ and
$3/4+3/2=9/4$. Their difference $5/4$ is a period. The dashed
arrow connects labels only. The motion may leave the suspension.}
\label{fig:four}
\end{figure}

A \emph{return} of a motion $F_t$ is an equality
\begin{equation}\label{eq:match}
 F_1 j(r,s,y)=j(r',s',u)=((r',u),(r',\phi^{s'}u)),
 \qquad (r,s),(r',s')\in\partial Q_h .
\end{equation}
This is exactly an intersection of $F_1K_h$ with $K_h$.
The radii of the two output particles must agree with each
other, but $r'$ may differ from $r$. The two labels can be on
different faces, as in Figure~\ref{fig:four}. A return alone
need not give a period. For the identity motion we can always
take $s'=s$. Even the change of face in Figure~\ref{fig:four}
can occur with coincident readings, as we show in
Section~\ref{sec:threshold}. The hypothesis $d>h$ in
\eqref{eq:time} excludes this possibility.

\subsection{Why take the boundary?}\label{sec:why}
The reason for the opposite signs in $\lambda$ is cancellation.
The Reeb equations give $\mathcal L_R\alpha=0$. For
$e(s,y)=\phi^s y$ we therefore have
\[
 (e^*\alpha)(\dot s,\dot y)
 =\alpha_{\phi^s y}(D\phi^s\,\dot y+\dot s R)=\alpha_y(\dot y)+\dot s .
\]
On pairs of equal radius the contributions from $\dot y$ cancel,
leaving
\begin{equation}\label{eq:pull}
 j^*\lambda=-r\alpha+r(\alpha+\dd s)=r\,\dd s,\qquad
 j^*\Omega=\dd r\wedge\dd s .
\end{equation}
The first projection recovers $r,y$ and the derivative in $s$
is nonzero in the second factor, so $j$ is an immersion.
Two labels have the same image only if they have the same $r,y$
and their times differ by a return time of $y$. Thus for
$h<S_\alpha$ the entire solid $j(Q_h\times Y)$ is embedded.
Conversely a traversal of period $T\le h$ identifies the labels
$(a,c,y)$ and $(a,c+T,y)$ on the inner face. This explains how
the first period is detected even on the boundary.

On the solid the two-form in \eqref{eq:pull} has rank two.
On each edge one coordinate is fixed, so the form vanishes.
Each face has dimension $1+\dim Y=2n$, half that of $P$, and
is therefore Lagrangian when embedded. Taking all four edges
closes the boundary. Oriented counterclockwise they give
\[
             \oint_{\partial Q_h} r\,\dd s
                   =0+bh+0-ah=wh .
\]
The two time faces join the radial faces, whose integrals have
opposite signs. When $h<S_\alpha$, rounding the corners inside
$Q_h$ gives a smooth closed Lagrangian. A loop on it projects to
a loop on the rounded boundary, and its integral of $\lambda$
is the enclosed area times its winding number. The area approaches
$wh$ as the rounding shrinks. This is how the four edges turn
the prescribed time window into the disk area used below.

\subsection{Cost and the main result}
A Hamiltonian motion of a nonempty compact set $K\subset P$ consists of
symplectic embeddings $F_t$ of a common open neighbourhood of $K$,
$0\le t\le1$, starting at inclusion, together with a smooth
Hamiltonian $H_t$ on their moving domains. We use
$\partial_t F_t=X_{H_t}\circ F_t$, $\iota_{X_H}\Omega=-\dd H$.
Set
\begin{equation}\label{eq:cost}
 \tr=\bigcup_{0\le t\le1}F_tK,\qquad
 E=\int_0^1\osc_{F_tK}H_t\,\dd t,\qquad
 \rmin=\min_{x\in\tr,\ i=0,1}r_i(x)>0 .
\end{equation}
Here $\osc_A H=\max_A H-\min_A H$. We charge the oscillation
on the moving set at each instant, and take the least radius
over the entire trace $\tr$. We write $E(F,K)$ when the generator
is understood. A motion displaces
$K$ if $F_1K\cap K=\varnothing$. Denote by $e_P(K)$ the infimum of
$\Hofer{G}=\int_0^1\osc_P G_t\,\dd t$ over compactly supported
Hamiltonians displacing $K$, with the same empty set convention.
Global Hofer length $\Hofer{G}$ dominates the moving cost.
The cutoff in Lemma~\ref{lem:cut} shows that taking the infimum
of moving costs over displacers gives the same $e_P(K)$.

Call a form \emph{hypertight} if it has no contractible Reeb traversal.

\begin{theorem}[Four edges in the open product]\label{th:edges}
For the prescribed form $\alpha$, a motion displacing $K_h$ at
cost $E\le wh$ implies
\begin{equation}\label{eq:alternative}
       S_\alpha\le h
          \qquad\text{or}\qquad h<\Sc(\alpha)< E/\rmin .
\end{equation}
In particular, $\rmin\ge w$ suffices for the first conclusion.
If $\xi$ admits any positive hypertight form, then for each
$0<h<S_\alpha$,
\begin{equation}\label{eq:sharp}
        e_P(K_h)=wh,\qquad E(F,K_h)>wh
        \quad\text{for every displacing motion}.
\end{equation}
\end{theorem}

In particular, suppose for contradiction that $\alpha$ has no
periodic orbit. Then $\alpha$ is itself hypertight. Every rectangle
embeds, and \eqref{eq:sharp} forces a return \eqref{eq:match}
for every motion of cost at most $wh$, including equality. The
remaining task is to make this return record positive time.

In \eqref{eq:sharp} the hypertight form may differ from $\alpha$,
which may itself have contractible orbits. In \eqref{eq:alternative}
a lower bound on the final radii gives no lower bound on $\rmin$,
so the period bound need not be uniform along a sequence of displacers.

\begin{corollary}[Universal reduction]\label{cor:main}
For a closed connected contact manifold with prescribed form, either of the
following constructions implies a periodic Reeb orbit.
\begin{enumerate}
\item A motion as in Theorem~\ref{th:edges} displacing $K_h$ at cost
at most $wh$, for some rectangle.
\item For some fixed $0<h<d$, a sequence of motions of cost at
most $w_kh$ on rectangles of height $h$ and widths $w_k$. On
every input $j(r,s,y)$ on the four faces whose output has equal
radii in the chosen band, write the output as $((r',u),(r',v))$.
Require $\dist_g(v,\phi^{s+d}u)$ to tend uniformly to zero
over all these inputs, for a fixed metric $g$ on $Y$.
\end{enumerate}
\end{corollary}
\begin{proof}
The first case is \eqref{eq:alternative}. In the second, any
displacing stage settles the question. Otherwise choose one
intersection per stage. With $T$ as in \eqref{eq:time} we have
$\phi^T v=\phi^{s+d}u$. Pass to a subsequence in the compact
space $Y\times[d-h,d+h]$ to obtain a positive period.
\end{proof}

Why is the second construction difficult? The Hamiltonian
$H=d\,r_1$ translates the second particle by exactly $d$, since
$\iota_R\dd(r\alpha)=-\dd r$. But its cost is $wd>wh$.
Reducing the shift to $h$ meets the cost bound and carries the
initial time face onto the final one. There the two readings
coincide, $c+h=s'$, and their difference is zero.
Section~\ref{sec:shift} allows $h$ to approach $d$ and gives a
condition that prevents the times in \eqref{eq:time} from tending
to zero.

\subsection{Scope and proof}
To see how the area forces a return, suppose again that the flow
has no periodic orbit. Take the area estimate in
Theorem~\ref{th:product} as given for the moment. It says in this
case that displacing a rounded rectangle costs at least the area
it encloses. Any one rounding loses area near the corners. But
a motion displacing the four faces also displaces every sufficiently
close rounding, by compactness. Taking the limit gives the full
lower bound $wh$.

Why does a return still follow at equality? During an interval
of zero cost the Hamiltonian is constant on the moving faces.
Its vector field is tangent to each of them, including both
incident faces at a corner. Thus the faces can only be
reparametrized. Lemma~\ref{lem:stop} uses this observation to
stop any displacer while it still displaces and at strictly
smaller cost. For the geometric argument one can go directly
from Theorem~\ref{th:product} and this lemma to
Section~\ref{sec:faces}.

The proof of the area estimate is independent of the earlier
reduction \cite{Five}, which puts the two particles in completions
of strong fillings of a contact five-manifold. There a trajectory
can enter either compact core, and the disk argument uses the
dimensions of the factors to exclude sphere bubbles. Here both
particles stay in open symplectizations. Exactness excludes
nonconstant holomorphic spheres in every dimension. The cone
metric is incomplete at zero, so an energy bound alone does
not confine the disks to a compact set.

Sections~\ref{sec:area}--\ref{sec:disk} prove the estimate for
any closed embedded Lagrangian in the product. Section~\ref{sec:depth}
bounds the depth of a disk by integrating the error in the Reeb
equation over level circles. Section~\ref{sec:disk} applies this
bound to a family of disks through one boundary point. The
unperturbed family is compact before we impose regularity. A
finite-dimensional perturbation near this compact set suffices.
The last two sections discuss the selection problem and examples.
For residually finite fundamental groups we can force a contractible
orbit from the displacement alternative even if the original
rectangle has overlapping sheets (Proposition~\ref{prop:cover}).
For contact lifts acting on the second factor alone, an exact
shift on the eligible inputs of just one time face determines
the full endpoint (Proposition~\ref{prop:loop}). The corresponding
uniform approximation fails on the circle
(Example~\ref{ex:circle}).

\section{Background and comparisons}\label{sec:context}
When the bibliography gives an arXiv version, numbered references
to results in that work refer to the indicated version.
\subsection{Existence and the prescribed form}
The problem originates in the work of Rabinowitz and Weinstein on
periodic Hamiltonian trajectories \cite{Rabinowitz,WeinsteinConvex,Weinstein}.
Viterbo proved existence for contact type hypersurfaces in Euclidean
space \cite{Viterbo}. For closed contact three-manifolds, Hofer's
holomorphic curve methods \cite{HoferReeb} and Taubes's theorem
\cite{Taubes} are fundamental. For the general question see
\cite[\S2.7]{Weyl}. In higher dimensions, existence criteria
include the presence of a plastikstufe \cite{AH}, appropriate open
books \cite{DGZ,Acu} and positive contact loops \cite{AFM,AFMSystolic}.
We assume none of these hypotheses. A solution for each form may
use a different rectangle and a different motion.

The fixed time interval is important even on a compact manifold.
For instance a dense nonperiodic trajectory in an invariant torus
returns arbitrarily close to its initial point. The times of
progressively closer returns outside a flow box must escape every
bounded interval. Closing results which vary the form, such as
\cite{IrieDense,CDPT,Irie}, concern a different source of
periodic orbits. We keep the prescribed vector field throughout
the return argument.

\subsection{The diagonal and its sweep}
The product $P$ itself is the symplectization of a contact manifold.
In the coordinates $r=r_1$, $\tau=\log(r_0/r_1)$ its primitive is
$r\gamma$, where
\[
 \Sigma=Y\times Y\times\R,\qquad \gamma=\alpha_1-e^\tau\alpha_0 .
\]
The diagonal $\Delta=\{(y,y,0)\}$ is Legendrian and the Reeb
field of $\gamma$ is $(0,R,0)$. A positive chord on $\Delta$
is precisely a periodic traversal on $Y$. The contact graph and
its translates also occur in the study of translated points
\cite{Sandon,CCDR,AM,Shelukhin,AA,CantH}. For a contactomorphism
$\psi$ with $\psi^*\alpha=e^f\alpha$, the graph $(y,\psi y,f(y))$
meets the time-$s$ translate of $\Delta$ when $\psi y=\phi^s y$
and $f(y)=0$. A pair of translated points can have different
base points. Formula~\eqref{eq:time} uses two times at one pair.

Mohnke's construction \cite{Mohnke} uses a Reeb sweep of a
Legendrian and a closed curve in the radius-time plane to obtain
a compact Lagrangian. The length of the chord-free interval controls
the area of a disk on that Lagrangian. For other approaches to chords see
\cite{Cieliebak,HT1,HT2,DRS,Zhou,BCant,BCS}. Start from the
time-$c$ translate of $\Delta$. For $h<S_\alpha$ the four faces
form the Lagrangian tetragon of Entov and Polterovich
\cite[\S1.2]{EP}. Their interlinking results under non-exactness
and stable non-exactness hypotheses \cite[Theorem~1.12]{EP}
use a Hamiltonian separating opposite faces to force a trajectory
between the other two. See also \cite{BEP,EPL,Ganor}.
We ask for an intersection of the entire
union with its time-one image. We charge the oscillation on the
moving union and allow the two labels of an intersection to lie
on any faces.

\subsection{Displacement and the two negative ends}
The area estimate belongs to the circle of ideas of Gromov,
Hofer and Chekanov \cite{Gromov,HoferEnergy,Chekanov}.
For formulations in geometrically bounded manifolds see
\cite{Tonnelier,Ziltener}. Shelukhin
\cite[Definitions~6--7 and Proposition~8]{ShelukhinChord} proves
that in the symplectization of a closed hypertight contact
manifold the displacement energy of a closed totally rational
Lagrangian is at least its rationality constant. This is the
positive generator of the group of integrals of the primitive
over all loops on the Lagrangian, with value $+\infty$ for the
zero group. The hypertight case of his proof uses Floer strips
in action windows \cite[pp.~8--9]{ShelukhinChord}.

Here the contact base $\Sigma$ is noncompact in the ratio of the
radii. A bound on $r_1$ leaves $r_0$ uncontrolled.
Theorem~\ref{th:product} uses only loops bounding disks in $P$.
It allows finite contractible periods and keeps track of the
minimum radius in each factor, even when both radii tend to zero.

The extraction of a closed Reeb orbit from a curve entering a
long end goes back to finite energy methods
\cite{HoferReeb,BEHWZ,EGH}. In Rabinowitz Floer theory
\cite{CF,AF,CFO}, Albers, Fuchs and Merry extract a Reeb orbit
from cylinders and use contractibility to control the negative
end \cite[Theorem~5.3 and proof of Theorem~3.9]{AFM}.
They also treat a finite contractible-period threshold by converting
a symplectic area bound at a radial cutoff into a Hofer energy
bound \cite[Theorem~2.18(1) and (3.4)--(3.9)]{AFMSystolic}.
Meiwes and Naef \cite[Proposition~2.8 and Theorem~2.11]{MN}
use a hypertight reference form for other supporting forms.
For a threshold involving low-index contractible Reeb orbits
under augmentation and grading hypotheses in a relative Floer
complex see \cite[Theorem~1.3]{DRSPersistence}.

Our domains below the cutoff have no boundary on the Lagrangian.
This permits an estimate by closed level curves on a disk, with
an explicit cutoff determined by the Hamiltonian motion.

\section{An area estimate on the product}\label{sec:area}
For a rounded rectangle the integral in Section~\ref{sec:why}
gives a lower bound for positive disk areas by Stokes' theorem.
To convert this into a bound on the cost of displacement, we
will deform the constant disk at a point of the Lagrangian.
There are two possible losses of compactness to address. A disk
can bubble off, or one of the two projections can approach radius
zero. The three terms in \eqref{eq:depthprice} measure these
possibilities, one for bubbling and one for each projection.

For a nonempty compact embedded Lagrangian $L\subset P$ without boundary put
\[
 A(L)=\inf\left\{a>0\ \middle|\ a=\int_{\D}u^*\Omega,\ \
        u:(\D,\partial\D)\to(P,L)\ \text{smooth}\right\}.
\]
Here $\D$ denotes the closed unit disk. The infimum can be zero or
infinite. Only periods of $\lambda|_L$ on loops bounding in $P$
enter this definition.

We allow a different positive contact form $\beta_i=f_i\alpha$
in each factor. Write
\begin{equation}\label{eq:aux}
 \rho_i=\frac{r_i}{f_i(y_i)},\qquad
 \eta_0=-\beta_0,\qquad \eta_1=\beta_1,\qquad
 \lambda=\rho_0\eta_0+\rho_1\eta_1 .
\end{equation}
We identify forms with their pullbacks. Reversing the sign of
$\beta_0$ reverses its Reeb field and preserves its contractible
periods. These changes of coordinates preserve the primitive
exactly. In particular $A(L)$, the motion and its cost have not
changed. Put $m_i=\min_{\tr}\rho_i$, using the trace of $L$.

\begin{theorem}[Area and depth]\label{th:product}
For every Hamiltonian motion displacing $L$ and every choice of
$\beta_0,\beta_1$ as above,
\begin{equation}\label{eq:depthprice}
 E(F,L)>\min\big\{A(L),\,m_0\Sc(\beta_0),\,m_1\Sc(\beta_1)\big\}.
\end{equation}
In particular if $\xi$ admits a hypertight form, then
$e_P(L)\ge A(L)$. If also $\lambda|_L$ is exact, no Hamiltonian
motion displaces $L$.
\end{theorem}

We first record two points concerning the moving set. They allow
the analytic argument to use a compactly supported Hamiltonian
and a strict energy margin.

\begin{lemma}[Cutoff on the trace]\label{lem:cut}
Let $K$ be nonempty and compact. Given $0<p_i<\min_{\tr}\rho_i$
and $\epsilon>0$,
there is a compactly supported Hamiltonian $G_t$ in
$\{\rho_0>p_0,\ \rho_1>p_1\}$ whose flow agrees with $F_t$ near $K$
and whose Hofer length is less than $E(F,K)+\epsilon$.
\end{lemma}
\begin{proof}
The extrema of $H_t$ on $F_tK$ vary continuously. Subtract a smooth
function of $t$ approximating their midpoint to within
$\epsilon/8$. On a sufficiently small relatively compact
neighbourhood of $\{(t,F_t x):x\in K\}$ in the moving domain the
absolute value is at most $\tfrac12\osc_{F_tK}H_t+\epsilon/4$.
Keep both strict radial inequalities on this neighbourhood.
Multiply by a smooth cutoff taking values in $[0,1]$, supported
there and equal to one near the trace in space and time. Extend
by zero. The vector field agrees near the trace, so uniqueness
of solutions and compactness give the claim.
\end{proof}

\begin{lemma}[Stopping early]\label{lem:stop}
For $K=L$, or $K=K_h$ with $h<S_\alpha$, a displacing motion
can be stopped at a displacing time with strictly smaller cost.
Both minimum radii in any coordinates \eqref{eq:aux} can only
increase upon restriction.
\end{lemma}
\begin{proof}
The displacing times form a relatively open subset of $[0,1]$.
Let $(t_0,1]$ be the component containing $1$. If the integral of
the oscillation there were zero, $H_t\circ F_t$ would be constant
on $K$ for every such $t$. Its Hamiltonian field is then tangent
to each Lagrangian face. At a corner it is tangent to both incident
faces and hence to their intersection. The face geometry follows
directly from \eqref{eq:pull}. On any compact subinterval,
the flow of $-X_{H_t\circ F_t}$ preserves $K$ in both directions,
and for such a trajectory $x(t)$,
\[
                 \frac{\dd}{\dd t}F_t(x(t))=0 .
\]
Thus $F_tK$ is stationary on $(t_0,1]$, contradicting
nondisplacement at $t_0$ by continuity. Some terminal part of
this interval therefore has positive cost. Stop at its left
endpoint and reparametrize. The trace only shrinks.
\end{proof}

It suffices to prove the weak inequality in \eqref{eq:depthprice}.
Indeed, apply it after Lemma~\ref{lem:stop}. Suppose then that $E$
is strictly below all three bounds. Choose $B$ and $p_i$ so that
\begin{equation}\label{eq:margin}
 E<B<A(L),\qquad 0<p_i<m_i,\qquad B/p_i<\Sc(\beta_i)
                    \quad(i=0,1).
\end{equation}
By Lemma~\ref{lem:cut} we have a compact displacer $G_t$ supported
above both cuts with $\Hofer{G}<B$. We fix these choices through
Section~\ref{sec:disk}.

\section{Closed level curves and the depth of a disk}\label{sec:depth}
In this section work in a single factor, writing $\eta$ for either
signed form in \eqref{eq:aux}, $R_\eta$ for its Reeb field and
$\varphi^t$ for its flow. Choose a cylindrical almost complex
structure $J$ compatible with $\dd(\rho\eta)$. Thus $J$ is
invariant under translation in $\log\rho$, sends
$\partial_{\log\rho}$ to $R_\eta$ and preserves $\ker\eta$.
Use $\pi$ for projection along $R_\eta$ on $Y$ and give $Y$ the
metric
\[
        |V|^2=\eta(V)^2+\dd\eta(\pi V,J\pi V).
\]
For a smooth loop $\gamma$ of duration $T>0$ with
$\eta(\dot\gamma)=1$, set
\[
       \Def(\gamma)=\int_0^T|\dot\gamma-R_\eta(\gamma)|^2\,\dd t .
\]

\begin{lemma}[A gap for contractible loops]\label{lem:gap}
For $0<C<\Sc(\eta)$ there is a number $\delta(C)>0$ such that
$\Def(\gamma)\ge\delta(C)$ for all such contractible loops of
duration $T\le C$.
\end{lemma}
\begin{proof}
Suppose that $\Def(\gamma_k)\to0$. For the length $\ell_k$,
orthogonality and Cauchy--Schwarz give
\begin{equation}\label{eq:length}
       \ell_k^2\le T_k\big(T_k+\Def(\gamma_k)\big).
\end{equation}
Pass to a subsequence with $T_k\to T\in[0,C]$. If $T=0$, the loops
have lengths tending to zero. A sufficiently short closed curve
lies in one of finitely many coordinate balls with uniform metric
and first derivative bounds. Subtract from $\eta$ the constant
coordinate covector with its value at the initial point. Its
integral around the loop is unchanged, and the remaining covector
is bounded along the loop by a constant times $\ell_k$. Thus
$T_k=\int_{\gamma_k}\eta\le C_0\ell_k^2$. Dividing
\eqref{eq:length} by $T_k$ gives a contradiction.

For $T>0$, choose a convergent subsequence of initial points with
limit $y$. The path $\varphi^{-t}\gamma_k(t)$ has length at most
\[
 \sup_{0\le t\le C}\|D\varphi^{-t}\|_\infty
             \sqrt{T_k\Def(\gamma_k)} .
\]
It follows that $\gamma_k(T_k t)$ converges uniformly on $[0,1]$
to $\varphi^{Tt}y$. The limit is a contractible traversal, contrary
to $T\le C<\Sc(\eta)$.
\end{proof}

\begin{lemma}[Bound on the depth]\label{lem:depth}
Let $u=(\rho,y):\D\to(0,\infty)\times Y$ be smooth with
$\rho>p>0$ on $\partial\D$. Suppose $u$ is $J$-holomorphic on a
neighbourhood of $\{\rho\le p\}$ and
\[
      \int_{\{\rho\le p\}} u^*\dd(\rho\eta)\le B,\qquad
      0<C=B/p<\Sc(\eta).
\]
Then
\begin{equation}\label{eq:depth}
           \left(\log p-\min_{\D}\log\rho\right)_+
                         \le C/\delta(C).
\end{equation}
\end{lemma}
\begin{proof}
Put $b=\log\rho$, and use $i$ for the complex structure on the
disk. Work in a conformal metric on the source. In the region
under consideration the Cauchy--Riemann equation gives
\begin{equation}\label{eq:cyl}
 y^*\eta=-\dd b\circ i,\qquad
 \pi\dd y\circ i=J\pi\dd y .
\end{equation}
For a regular $v<\log p$, orient the components of $b=v$ as the
boundary of $\{b\le v\}$. All components are circles (Figure~\ref{fig:levels}). Their unit
tangent $\tau=i\nabla b/|\nabla b|$ satisfies
$\eta(\dd y(\tau))=|\nabla b|$. Each projected loop contracts in
$Y$ by using $y$ on the disk it bounds in the domain. This use of
the full projection does not require holomorphicity inside that
circle.

Let $a(v)$ be the sum of the actions of the level circles.
Stokes' theorem gives
\begin{equation}\label{eq:stokes}
 a(v)=\int_{\{b\le v\}}y^*\dd\eta,\qquad
 e^v a(v)=\int_{\{b\le v\}}u^*\dd(\rho\eta)\le B .
\end{equation}
The first integrand is nonnegative. Compare $v$ with higher
regular values tending to $\log p$. This gives the uniform
bound $a(v)\le B/p$ even at arbitrarily low levels. By monotone
convergence the total $\dd\eta$-area on $\{b<\log p\}$ is at most
$C$ as well.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Stealth,scale=.93,font=\small]
 \draw[fill=black!3] (0,0) circle (1.77);
 \draw[fill=black!12] plot[smooth cycle,tension=.78] coordinates
 {(-1.24,.03) (-.94,.95) (.18,1.21) (1.04,.72) (1.3,-.31)
 (.68,-1.12) (-.56,-1.01)};
 \draw[thick,fill=white] (-.48,.16) ellipse (.55 and .64);
 \draw[thick,fill=white] (.64,-.23) ellipse (.36 and .44);
 \draw[-{Stealth}] (-.48,.8) -- ++(-.075,0);
 \draw[-{Stealth}] (.64,.21) -- ++(-.075,0);
 \node at (-.48,.15) {$b<v$};
 \node[anchor=east] at (-1.72,1.22) {$\partial\D$};
 \draw (-1.72,1.14)--(-1.39,1.09);
 \node at (0,-2.15) {domain of one projection};
 \draw[->] (2.2,0)--node[above] {$u$} (3.26,0);
 \draw[->] (3.93,-1.68)--(3.93,1.95) node[above] {$b$};
 \fill[black!10] (3.96,-1.58) rectangle (8.49,.77);
 \draw (3.88,.77)--(8.5,.77) node[right] {$\log p$};
 \draw[dashed] (3.88,-.53)--(8.5,-.53) node[right] {$v$};
 \draw[thick] (4.34,1.53).. controls (4.7,-2.65) and (5.31,-1.83)..(5.95,-.07)
 .. controls (6.46,1.12) and (7.16,-3.53)..(8.13,1.6);
 \node at (6.16,1.33) {$\rho>p$};
 \node at (6.17,-2.15) {logarithmic height along a slice};
\end{tikzpicture}
\caption{Below the cutoff the perturbation vanishes in both factors.
Every occupied regular level in the projection contains a whole
circle. Even one such circle contributes at least $\delta(C)$
to the integrand in \eqref{eq:coarea}.}
\label{fig:levels}
\end{figure}

Parametrize each projected circle $\gamma$ by
$\dd t=|\nabla b|\,\dd\ell$, where $\ell$ denotes arclength in
the source. It then satisfies $\eta(\dot\gamma)=1$ for a time
$T\le a(v)$. Its contribution to $\Def$ is
\[
          \int_{\text{circle}}
          \frac{|\pi\dd y(\tau)|^2}{|\nabla b|}\,\dd\ell .
\]
Indeed with $\nu=\nabla b/|\nabla b|$ and $\tau=i\nu$,
\eqref{eq:cyl} gives
$y^*\dd\eta(\nu,\tau)=|\pi\dd y(\tau)|^2$.
We count circles in the domain, even when their projections
coincide. Coarea on the regular set
\cite[Theorem~2.1 and Corollary~2.2]{Nicolaescu}, dropping any nonnegative
contribution on the critical set, gives
\begin{equation}\label{eq:coarea}
   \int_{\min b}^{\log p}\sum_{\gamma\text{ at }v}
       \Def(\gamma)\,\dd v
   \le\int_{\{b<\log p\}}y^*\dd\eta\le C
\end{equation}
when $\min b<\log p$. Every intervening value is attained and
almost every one is regular. Apply Lemma~\ref{lem:gap} to one
circle at each such level to obtain \eqref{eq:depth}.
\end{proof}

\smallskip
\noindent\textit{Extraction at the negative end.}
Keep $J,p,B$ fixed in Lemma~\ref{lem:depth}, dropping only the
restriction $C<\Sc(\eta)$ on $C=B/p$. Suppose a sequence of such disks has
depths $D_k=\log p-\min_{\D}\log\rho_k\to\infty$.
The estimates \eqref{eq:stokes}--\eqref{eq:coarea} still hold.
Averaging over this interval of levels gives a regular circle
whose projection $\gamma_k$ has duration $0<T_k\le C$ and
$\Def(\gamma_k)\le 2C/D_k$. The proof of Lemma~\ref{lem:gap}
excludes $T_k\to0$ along any subsequence. After passage to a
subsequence, $T_k\to T\in(0,C]$ and $\gamma_k(T_k t)$ converges
uniformly on $[0,1]$ to a contractible traversal $\varphi^{Tt}y$.

\begin{example}[The strict cutoff]\label{ex:depth}
Take $Y=S^{2n-1}$, $n\ge2$, with
$\eta=\operatorname{Im}\sum\overline y_j\,\dd y_j$.
Here $R_\eta=iy$ and $\Sc(\eta)=2\pi$. In the coordinates
$w=\rho y$ on punctured complex space the standard complex
structure is cylindrical and compatible with $\dd(\rho\eta)$.
Indeed it takes the radial Euler field to the circle generator
and preserves the complex tangencies. The primitive is
$\rho\eta=\operatorname{Im}\sum_j\bar w_j\,\dd w_j/|w|$.
Use the disks
$w(z)=(\epsilon,2z,0,\ldots,0)$, $|z|\le1$, with $0<\epsilon<1$.
Their boundaries lie above $p=1$ and their minimum radii tend
to zero. On $\rho=1$ the second coordinate traces a circle
of radius $\sqrt{1-\epsilon^2}$. The area below the cut is
$2\pi(1-\epsilon^2)$ by Stokes. Thus a common bound $B/p=\Sc(\eta)$
does not control depth. This example concerns only
Lemma~\ref{lem:depth}. No common Lagrangian boundary condition
is asserted.
\end{example}

\section{Displacement and the disk through a point}\label{sec:disk}
We prove Theorem~\ref{th:product}. Take the data in
\eqref{eq:margin} and $G$ given there. In the coordinates
\eqref{eq:aux}, use the product $J=J_0\oplus J_1$ of two
cylindrical structures as in Section~\ref{sec:depth}. Thus $J_0$
is adapted to the signed form $-\beta_0$. No change of structure
between the two ends of either factor is necessary. Use the metric
$\Omega(\cdot,J\cdot)$ on $P$.

\subsection{A finite plateau}
Fix $x_*\in L$ and $\zeta\in\partial\D$. Parametrize the disk
minus two other boundary points by a strip
$(\sigma,t)\in\R\times[0,1]$ with $i\partial_\sigma=\partial_t$.
Take a smooth compactly supported function $\chi$ on $\R$
rising monotonically from zero to one, equal to one on a plateau
of length $N$, then decreasing monotonically to zero. For
$0\le q\le1$ put $W=q\chi(\sigma)G_t$. Consider solutions
\begin{equation}\label{eq:disk}
 \begin{split}
 \partial_\sigma u+J(u)(\partial_tu-X_W(u))&=0,\\
 u(\partial\D)\subset L,\qquad u(\zeta)&=x_*,
          \qquad [u]=0\ \text{in }H_2(P,L;\Z).
 \end{split}
\end{equation}
The domain is fixed and includes both removed points. The
equation is holomorphic near them. For cutoff disk equations and
the use of a long plateau compare \cite[\S3]{Oh} and
\cite[Proposition~5.4]{FOOO}.

For a solution in any class the energy identity reads
\begin{equation}\label{eq:energy}
 \mathcal E(u)=\int_{\R\times[0,1]}|\partial_\sigma u|^2\,\dd\sigma\,\dd t
 =\int_\D u^*\Omega+
       \int_{\R\times[0,1]}(\partial_\sigma W)(u)\,\dd\sigma\,\dd t .
\end{equation}
Indeed $\partial_tu-X_W=J\partial_\sigma u$ and
$\Omega(\partial_\sigma u,X_W)=\dd_xW(\partial_\sigma u)$.
The total derivative of $W(\sigma,t,u)$ integrates to zero.
The rising and falling transitions together contribute at most
$q\Hofer{G}$. Hence $\mathcal E(u)<B$ in the zero class.

At $q=0$ the only solution is $u\equiv x_*$. At $q=1$ write
$\Psi^t$ for the flow of $G$. On each plateau slice the path
$(\Psi^t)^{-1}u(\sigma,t)$ runs from $L$ to $(\Psi^1)^{-1}L$.
These compact sets are disjoint, with positive distance $D_0$.
Compact support gives $M=\sup_{t,x}\|D_x(\Psi^t)^{-1}\|<\infty$.
The speed of the path is at most $M|\partial_tu-X_{G_t}|$.
Consequently
\[
       \int_0^1|\partial_\sigma u|^2\,\dd t
       =\int_0^1|\partial_tu-X_{G_t}|^2\,\dd t
       \ge (D_0/M)^2 .
\]
Fix $N>B(M/D_0)^2$. There is no solution of \eqref{eq:disk} in the zero class
at $q=1$.

\subsection{Confinement in both coordinates}
If $\rho_i\le p_i$ for \emph{either} factor, the Hamiltonian
vanishes in a neighbourhood, whatever the other radius. On this
region the projections are holomorphic, and both projected
symplectic areas are nonnegative summands of the energy. In
particular the $i$th projection has area at most $B$ on
$\{\rho_i\le p_i\}$. Its boundary is above $p_i$. Apply
Lemma~\ref{lem:depth} with $C_i=B/p_i<\Sc(\eta_i)$ to conclude
\[
        \rho_i\ge p_i\exp(-C_i/\delta_i(C_i)),\qquad i=0,1.
\]
The constants need only work for the one fixed displacer.
Choose upper cuts above the radii of $L$ and of the support of $G$.
In the region above each such cut the corresponding projection
is holomorphic. There $\Delta\log\rho_i$ is the nonnegative
density of $y_i^*\dd\eta_i$ by \eqref{eq:cyl}. The maximum
principle bounds both radii above. This places all solutions in one
compact subset of $P$.

\subsection{Compactness before regularization}\label{sec:compact}
We give details since a bound on the strip energy need not give a
compact target on a cone. Use the graph construction
\cite{Gromov,AkveldSalamon} for $z\mapsto(q,z,u(z))$ in
$\C\times\C\times P$. The almost complex structure is standard in
the first factor, $J$ vertically, and on the two strip directions
is given by
\[
 \widetilde J\partial_\sigma=\partial_t+X_W,\qquad
 \widetilde J\partial_t=-\partial_\sigma-JX_W .
\]
Here $q$ is the real part of the first coordinate. Extend the
smooth forcing across the boundary of the disk, using zero near
the two punctures. These prescriptions square to minus the
identity and make both base projections holomorphic. A graph
is holomorphic exactly when the first line of \eqref{eq:disk}
holds. Its boundary lies on the totally real submanifold
$\R\times\partial\D\times L$, as is seen by projection and then
vertical restriction.

The bounds on both radii put the graphs in a common compact
set. Enlarge it to include $[0,1]\times\partial\D\times L$,
which contains all boundary images. Choose a relatively compact
open neighbourhood of this set in the domain of $\widetilde J$.
On this neighbourhood $\Omega$ plus a
sufficiently large multiple of the sum of the two standard base
area forms tames $\widetilde J$. Indeed the mixed term is bounded
by a constant times the product of the base and vertical norms.
The graph areas in this form are constant since $[u]=0$.
Thus we can apply unmarked disk compactness \cite[Theorem~1.1 and \S\S1.3--1.5]{FZ}.

The first coordinate in the limit is constant. The area form of
the disk coordinate and $\Omega$ both restrict to zero on
$\R\times\partial\D\times L$. Pairing them with the preserved
relative class gives total disk degree one and total vertical
area zero. Every nonconstant disk projection is a proper
holomorphic self-map of positive degree and every sphere
projection is constant. Thus one disk projects by an automorphism.
Parametrize it by its projection, so its vertical part $u_0$
solves the equation at the limiting $q$. All remaining
components are vertical and $J$-holomorphic.

Exactness excludes nonconstant spheres. Each nonconstant vertical
disk has area $A_b\ge A(L)$. The vertical area identity and
\eqref{eq:energy} in the actual class of $u_0$ give
\[
       \int_\D u_0^*\Omega=-\sum_b A_b,\qquad
       \mathcal E(u_0)+\sum_b A_b\le q\Hofer{G}<B<A(L).
\]
Thus there is no nonconstant bubble. A nontrivial residual tree
would have a constant leaf, contrary to stability. Smooth
convergence holds up to the boundary after reparametrization.
The base projections of the reparametrized graphs are precisely
the reparametrizing automorphisms, converging smoothly to an
automorphism. Undoing them gives smooth convergence on the
original disk. This recovers the fixed boundary value at $\zeta$
and proves compactness of the solution set $Z$ of \eqref{eq:disk}.

\subsection{A local regularization and parity}\label{sec:parity}
We include the argument reducing transversality to ordinary
finite-dimensional Sard. Use the space of $W^{1,p}$ disks for
$p>2$, with boundary on $L$, the point constraint built in and
the indicated homology class. The point constraint defines a
smooth submanifold by Sobolev embedding into continuous maps
and the freedom to prescribe a boundary tangent vector at $\zeta$.
Take the smooth equation as a section with $L^p$ target of
antilinear forms on the compact disk, using the strip expression
on the support of the forcing. Elliptic regularity gives smooth
solutions. For fixed $q$ the Fredholm index before imposing
the point is $\dim L+\mu([u])$ by the real boundary index
formula \cite[Theorem~C.1.10]{MS}, see also
\cite{WendlBoundary,CantIndex}. The Maslov index vanishes in the
zero class. It pairs with relative homology by the first Chern
class of $(\det_\C TP)^{\otimes 2}$ relative to the squared
unit real volume element of $TL$ along $L$. The square is
independent of orientation. Subtracting $\dim L$ for the point and adding one for
$q$ gives index one. There is no quotient by automorphisms.
At $q=0$ the fixed-parameter linearization at the constant disk
is an isomorphism. Indeed the ordinary real boundary operator
is onto and its constant kernel evaluates isomorphically to
$T_{x_*}L$.

For $0<q<1$ allow additional terms
\[
                 q(1-q)\sum_{\nu=1}^k a_\nu B_\nu(\sigma,t,x)
\]
in $W$, with the $B_\nu$ smooth and compactly supported in the
strip interior times $P$. At any fixed solution the variations
using all such tests contain every smooth compactly supported
interior section of the equation bundle. In fact one prescribes
the target differential of a Hamiltonian at $u(z)$ separately
for each $z$, using local coordinates, a target cutoff and a
partition of unity in the domain. Both the symplectic pairing
and $J$ are invertible. This prescription works also for constant
maps and maps with self-intersections.

The interior sections are dense in $L^p$, so their images span
the finite-dimensional cokernel. Finitely many tests suffice at
a solution. Surjectivity is open for these Fredholm operators,
and compactness of $Z$ gives a common finite list. The surjections have
bounded right inverses since their kernels are finite dimensional.
By the implicit function theorem the augmented zero set near $Z\times\{0\}$ is thus a smooth manifold of
dimension $1+k$ with boundary only at $q=0$. There the fixed-$q$
operator remains onto, the perturbations vanish and the projection
to the coefficients is a submersion.

Choose a relatively open neighbourhood $V$ of $Z\times\{0\}$
with compact closure inside this manifold. Its relative frontier
is compact and has no point above $a=0$. All sufficiently small
coefficients therefore miss the frontier. For a small regular
value of the projection $V\to\R^k$, the fibre in $V$ is compact
and one-dimensional. Its only boundary point is the constant
disk at $q=0$, which persists for all small coefficients. This
contradicts parity. Only the unperturbed family required a global
compactness argument. This proves the weak estimate, and
Lemma~\ref{lem:stop} completes Theorem~\ref{th:product}.

\begin{remark}\label{rem:trace}
The auxiliary forms may be chosen after the motion. For example,
write
\[
  \Lambda_i(\tr)=\sup\{\Sc(f\alpha): f\in C^\infty(Y),\ f>0,\
              f(y_i)\le r_i\ \text{on }\tr\}.
\]
This is the supremum of $m_i\Sc(\beta_i)$ over all positive
$\beta_i$, by rescaling each form by $m_i$. The choices in the
two factors are independent. Taking suprema first gives
$E\ge\min\{A(L),\Lambda_0(\tr),\Lambda_1(\tr)\}$. Stop early as in
Lemma~\ref{lem:stop}. Since both suprema can only increase on a
smaller trace, the inequality is strict even for unattained
suprema. Thus unbounded contractible periods in the sense
$\sup_{0<f\le1}\Sc(f\alpha)=+\infty$ suffice for the conclusion
$e_P(L)\ge A(L)$, by rescaling by $\rmin$.
\end{remark}

\section{From a smooth suspension to four edges}\label{sec:faces}
\subsection{The area of the suspension}
Return to the prescribed form $\alpha$ and assume $h<S_\alpha$.
By Section~\ref{sec:why}, $j$ embeds $Q_h\times Y$. For a smooth
closed planar disk $D\subset\operatorname{int}Q_h$ put
\[
              L_D=j(\partial D\times Y),\qquad
              |D|=\int_D\dd r\wedge\dd s .
\]
As on a straight edge, \eqref{eq:pull} vanishes in degree two on
$\partial D\times Y$, so $L_D$ is Lagrangian. For any disk $u$
with boundary on $L_D$, compose its boundary map with
$j^{-1}$ and then project to $\partial D$. If the resulting
map has degree $k$ in the boundary orientation, then
\[
 \int_\D u^*\Omega
 =\int_{\partial\D}u^*\lambda
 = k\oint_{\partial D}r\,\dd s=k|D|.
\]
Conversely $j(D\times\{y\})$ has area $|D|$ for every $y$.
Thus the first term $A(L_D)$ of \eqref{eq:depthprice} is exactly
$|D|$. The other two terms depend on the radii during the motion.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \draw[->] (0,0)--(5,0) node[right] {$r$};
 \draw[->] (0,0)--(0,3.65) node[above] {$s$};
 \fill[black!9,rounded corners=9pt] (.93,.63) rectangle (4.19,2.92);
 \draw[rounded corners=9pt] (.93,.63) rectangle (4.19,2.92);
 \draw[thick] (.74,.44) rectangle (4.38,3.11);
 \node at (2.56,1.78) {$D$};
 \node[below] at (.74,0) {$a$};
 \node[below] at (4.38,0) {$b$};
 \node[left] at (0,.44) {$c$};
 \node[left] at (0,3.11) {$c+h$};
 \draw[dotted] (.74,0)--(.74,.44)--(0,.44);
 \draw[dotted] (4.38,0)--(4.38,.44);
 \draw[dotted] (0,3.11)--(.74,3.11);
 \draw[thick] (6.35,.44) rectangle (8.71,3.11);
 \draw[thick,dashed] (9.18,.44) rectangle (11.54,3.11);
 \foreach \y in {1.17,2.34}{
  \draw[->] (7.53,\y)--(10.36,\y);}
 \node[fill=white] at (8.94,1.77) {$w+\epsilon$};
 \draw[<->] (6.35,.15)--(8.71,.15) node[midway,below] {$w$};
 \draw[<->] (11.84,.44)--(11.84,3.11) node[midway,right] {$h$};
\end{tikzpicture}
\caption{The smooth boundaries on the left approach all four
edges. On the right, a common radial translation displaces the
edges at cost $(w+\epsilon)h$. The small gap is essential for
this displacer.}
\label{fig:faces}
\end{figure}

\Needspace{7\baselineskip}
\subsection{The sharp threshold}\label{sec:threshold}
\begin{proposition}\label{prop:faces}
If $h<S_\alpha$, any motion displacing $K_h$ satisfies
\begin{equation}\label{eq:faces}
 E(F,K_h)>\min\{wh,m_0\Sc(\beta_0),m_1\Sc(\beta_1)\},
\end{equation}
where $m_i$ is computed on the trace of the four faces.
Moreover $e_P(K_h)\le wh$.
\end{proposition}
\begin{proof}
Choose disks $D_k$ inside the rectangle, with boundaries converging
in Hausdorff distance to $\partial Q_h$ and areas tending to $wh$.
One may use inscribed superellipses of increasing even exponent,
then shrink them slightly (Figure~\ref{fig:faces}). For large $k$
the same motion is defined near $L_{D_k}$. Compact separation at
time one implies that it displaces $L_{D_k}$. On a compact
neighbourhood of $K_h$ the functions $H_t\circ F_t$ and
$\rho_i\circ F_t$ are uniformly continuous jointly with $t$.
Their extrema on $L_{D_k}$ converge uniformly in $t$ to those
on $K_h$. Thus both the costs and the minimum radii converge.
Theorem~\ref{th:product} gives the weak version of
\eqref{eq:faces}. Lemma~\ref{lem:stop} gives strictness.

For the upper bound translate both radii by $w+\epsilon$,
$\epsilon>0$. Extend the $s$-interval slightly, keeping its
length below $S_\alpha$, and extend the radial interval to an
open interval containing $[a,b+w+\epsilon]$. On the resulting
embedded solid prescribe
\[
                  H=-(w+\epsilon)(s-c-h/2).
\]
The solid is coisotropic. Indeed the kernel of its restricted
form is $TY$ by \eqref{eq:pull}, of dimension equal to the
codimension. Extend $H$ smoothly to an ambient neighbourhood
of the compact swept portion. Since $\dd H$ annihilates the
kernel, the field is tangent to the solid and projects to the
planar velocity $(w+\epsilon,0)$. All angular labels are allowed.
The image therefore misses $K_h$ and the moving oscillation
is $(w+\epsilon)h$. Lemma~\ref{lem:cut} gives the upper bound
by letting both errors tend to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:edges}]
If $S_\alpha>h$, take $\beta_0=\beta_1=\alpha$ in
\eqref{eq:faces}. A displacer with $E\le wh$ forces
$\rmin\Sc(\alpha)<E$, proving \eqref{eq:alternative}. For a
hypertight reference $\beta$ take $\beta_0=\beta_1=\beta$ instead.
Both terms involving $\Sc$ are infinite, so every displacer
costs strictly more than $wh$. Global length dominates moving
cost. The upper bound in Proposition~\ref{prop:faces} now gives
\eqref{eq:sharp}.
\end{proof}

The same planar calculation illustrates the role of the shift
in Figure~\ref{fig:four}. Take $Q_1=[1,2]\times[0,1]$ and scale
the contact form so that $S_\alpha>2$. On the swept solid use
$H=r/4-s/2$, extended as in the proof of
Proposition~\ref{prop:faces}. The planar velocity is $(1/2,1/4)$
and the cost on the faces is $3/4<wh=1$. The label $(1,3/4)$
returns at $(3/2,1)$. Here the actual increase is $1/4$ and
both readings give $1$. A period of $5/4$ is impossible.

\begin{corollary}[A uniform formulation]\label{cor:uniform}
Fix $a,b,c,\alpha$ and let $\mathcal H$ be the set of embedded
heights for the four faces. For every contact form,
\[
 S_\alpha<\infty\quad\Longleftrightarrow\quad
                  \sup_{h\in\mathcal H} e_P(K_h)<\infty .
\]
If $\xi$ admits a hypertight form, the supremum is $wS_\alpha$.
\end{corollary}
\begin{proof}
We have $\mathcal H=(0,S_\alpha)$. If $S_\alpha$ is finite,
the upper bound gives a supremum at most $wS_\alpha$.
If $S_\alpha=\infty$, the prescribed form is itself hypertight,
so the energies are exactly $wh$ for arbitrarily large $h$.
Equation~\eqref{eq:sharp} gives the last assertion.
\end{proof}

To use the equivalence one needs a bound independent of the
first period. Without a hypertight reference the argument gives
no formula for $S_\alpha$ in terms of a finite supremum.

\section{A prescribed shift and the open problem}\label{sec:shift}
\subsection{Which inputs must be tested?}
Fix $d>0$ and an \emph{adapted} metric $g$ on $Y$, meaning that
$g(R,\cdot)=\alpha$. One obtains such a metric by making $R$
unit and orthogonal to $\xi$ and choosing any metric on $\xi$.
A label $(r,s,y)\in\partial Q_h\times Y$ is \emph{eligible} if
\[
            F_1j(r,s,y)=((r',u),(r',v)),\qquad a\le r'\le b .
\]
Every return \eqref{eq:match} is eligible. Eligibility alone
makes no assertion about the existence of a second time $s'$.
For example, if $a<r'<b$, a return would require $v=\phi^c u$
or $v=\phi^{c+h}u$. On a radial face the whole interval of
times is available. On eligible labels put
\begin{equation}\label{eq:lag}
 z=\phi^{s+d}u,\qquad
 \varepsilon=\sup_{\mathrm{eligible}}\dist_g(v,z),\qquad
 \ell(v,z)=\alpha_v(\exp_v^{-1}z).
\end{equation}
Set $\varepsilon=0$ for the empty set and use $\ell$ only at
distances below the injectivity radius. Eligibility can be
tested before finding $s'$. If a face has more than one
parametrization at a point we test all its labels.

\begin{theorem}[Fixed shift, variable height]\label{th:shift}
For a sequence of rectangles and motions with $\alpha,g,d$ fixed,
suppose that
\begin{equation}\label{eq:sequence}
 0<h_k<d,\qquad E_k\le w_kh_k,\qquad \varepsilon_k\to0 .
\end{equation}
Put $\delta_k=d-h_k$. For all sufficiently large $k$, assume on
every eligible label the implication
\begin{equation}\label{eq:strip}
 0\le s-c_k\le\varepsilon_k-\delta_k
      \quad\Longrightarrow\quad
       \ell(v,z)<\delta_k+s-c_k .
\end{equation}
Then $\alpha$ has a periodic orbit. More precisely, with
$H=\liminf_k h_k$ either
$S_\alpha\le d+H$ or, along every subsequence with $h_k\to H$,
all sufficiently late stages displace the faces and satisfy
\begin{equation}\label{eq:late}
            d+H<S_\alpha\le\Sc(\alpha)<E_k/r_{*,k}.
\end{equation}
If $\xi$ admits a hypertight form, only the first case occurs.
\end{theorem}
\begin{proof}
Take a subsequence with $h_k\to H$. If it contains infinitely
many stages with an intersection, take a return at each of them.
Suppress the index. With $x=s-c$ and $q=c+h-s'$ we have
\[
       T=d+s-s'=\delta+x+q,\qquad z=\phi^T v .
\]
Fix $0<\tau<\min\{d,\inj(Y,g)\}$. Reeb trajectories are
unit-speed geodesics for $g$ (compare
\cite[Proposition~3.3]{GeigesVolume}). Indeed, for the
Levi-Civita connection and any $V$,
\[
     0=\dd\alpha(R,V)=g(\nabla_R R,V)-g(\nabla_V R,R)
                        =g(\nabla_R R,V).
\]
If $T\le\tau$, then $\exp_v^{-1}z=TR_v$ and
\[
                   \delta+x\le T=\ell(v,z)=\dist_g(v,z)
                                \le\varepsilon .
\]
This violates \eqref{eq:strip} at all sufficiently late stages.
Thus $(v,T)$ has a limit along a further subsequence in
$Y\times[\tau,2d]$. The limiting error is zero and the limiting
time is at most $d+H$.

If $S_\alpha>d+H$, every subsequence realizing $H$ must therefore
eventually consist of displacing stages. Since $h_k<d<S_\alpha$,
Theorem~\ref{th:edges} gives a finite contractible period strictly
below $E_k/r_{*,k}$ at each of those stages. This proves the second
alternative. A hypertight reference rules out these displacements
by \eqref{eq:sharp}.
\end{proof}

\begin{corollary}\label{cor:simple}
If $\varepsilon_k<d-h_k$ eventually, the strip condition is empty.
If $r_{*,k}\ge w_k$ eventually, the bound $S_\alpha\le d+H$
holds under the hypotheses of Theorem~\ref{th:shift}. A single
motion of cost at most $wh$, $0<h<d$, satisfying $v=\phi^{s+d}u$
on all eligible labels gives either $S_\alpha\le d+h$ or a
contractible period less than $E/\rmin$.
\end{corollary}
\begin{proof}
For the radial assertion $E_k/r_{*,k}\le h_k<d$. In the last
assertion apply the theorem to the constant sequence and use
\eqref{eq:late}.
\end{proof}

\subsection{Geometric selection}
\begin{problem}\label{prob:open}
Given a prescribed closed contact manifold $(Y,\alpha)$, construct
in $X^-\times X$, without using a periodic orbit as input, either
\begin{enumerate}
\item a rectangle and a motion displacing $K_h$ at cost at most $wh$, or
\item a fixed $d>0$, an adapted metric $g$ and a sequence satisfying
\eqref{eq:sequence} and \eqref{eq:strip}.
\end{enumerate}
The cost and endpoint conditions at a given stage must hold for
the same motion.
\end{problem}
A solution for every prescribed form would prove the Weinstein
conjecture by Theorems~\ref{th:edges} and~\ref{th:shift}. It
suffices to construct the data under the assumption of aperiodicity.
In that argument $\alpha$ itself supplies the hypertight reference.
There is no requirement that a lower bound for $r_{*,k}$ persist
as $k$ varies. Each disk argument concerns a single motion.

The identity costs zero but gives $s'=s$ and no increase in
separation. Conversely the obvious increase by $d$ on the second
particle costs $wd>wh$. The next section examines how this
discrepancy can disappear and why a weak estimate at the initial
edge is insufficient.

\section{Examples and limitations}\label{sec:examples}
\subsection{Exact shifts from contact loops}
A positive contact loop supplies examples for every supporting
form. The existence of a closed orbit in this case is known
\cite[Theorem~1.1]{AFM}, with quantitative results in
\cite{AFMSystolic}. Here the question is which motions in
Problem~\ref{prob:open} such a loop supplies. We give a converse
within a restricted class of motions.

Let $g_t$ be a contact isotopy based at the identity with
$g_t^*\alpha=\mu_t\alpha$. Its lift
\[
             \widehat g_t(r,y)=(r/\mu_t(y),g_t y)
\]
preserves $r\alpha$. We use the identity on the first factor
and this lift on the second. Call this a split motion in the
following proposition. The contact Hamiltonian of an isotopy
$\psi_t$ is the function $k_t=\alpha(\dot\psi_t\circ\psi_t^{-1})$
on $Y$. A positive loop is a smooth loop based at the identity
with $k_t>0$ everywhere, with no requirement on its homotopy
class \cite{Order}.

For a split motion, testing the shift at the eligible labels of
one time face appears to leave the endpoint free where the lift
changes the radius. The contact volume prevents this freedom.

\begin{proposition}[One time face]\label{prop:loop}
If a split motion satisfies $v=\phi^{s+d}u$ for a fixed $d>0$ on
all eligible labels of one time face of $K_h$, then $g_1=\phi^d$.
Thus every label is eligible and realizes the exact shift.

There is a positive contact loop on $(Y,\xi)$ if and only if,
for the prescribed $\alpha$, there exist $d>0$, a rectangle of
height $0<h<d$ and a split motion of cost $E\le wh$ satisfying
this shift condition on one time face.
\end{proposition}

We use the following elementary observation. Fix a smooth volume
form $\omega$ on a closed connected manifold. Suppose an
orientation-preserving diffeomorphism $f$ with $f^*\omega=J_f\omega$
fixes every point of $Z=\{J_f=1\}$. Then $f$ is the identity.
We include the argument since $1$ may be a critical value of $J_f$.

\begin{proof}[Proof of the observation]
The total volume gives $Z\ne\varnothing$. The map $f$ permutes
the connected components of the complement. Suppose $U$ is one
of them. Choose $z\in\partial U\subset Z$ and use local
coordinates about $z=f(z)$. Put $N=Df_z-I$. We show that $U$
meets $f(U)$.

If $\operatorname{rank}N\ge2$, two components of $f-\mathrm{id}$
with independent differentials cut out a smooth submanifold of
codimension two containing $Z$ locally. In a small straightening
chart the complement of this plane in a ball is connected and
dense. Thus the ball minus $Z$ is connected. For $x\in U$
sufficiently close to $z$, both $x$ and $f(x)$ lie in this
complement of $Z$, as required.

If $\operatorname{rank}N\le1$, then $\det(I+tN)$ is affine in $t$
and equals one at $0$ and $1$. Hence the maps $I+tN$ have a
common positive lower bound $m$ on their least singular values
for $0\le t\le1$. On a convex coordinate ball about $z$ with
$\|Df_x-Df_z\|<m/2$, put $F_t(x)=x+t(f(x)-x)$. Integration
along segments gives
\[
             |F_t(x)-F_t(y)|\ge(m/2)|x-y|.
\]
Choose $x\in U$ so near $z$ that $x$ and $f(x)$ are both in the
ball. The segment $F_t(x)$ stays in it and misses $Z$, since
$F_t$ is injective there and fixes every point of $Z$ in the ball.
Again $f(x)\in U$.

Thus $f(U)=U$. But $J_f-1$ has a strict constant sign on $U$,
whereas $\int_U(J_f-1)\omega=\int_{f(U)}\omega-\int_U\omega=0$.
Consequently $Z$ is the entire manifold.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:loop}]
On the chosen time face the initial second angular point
$x=\phi^s y$ ranges over $Y$. The output radii are $r$ and
$r/\mu_1(x)$, so eligibility means exactly $\mu_1(x)=1$. At such
points the shift condition gives $g_1 x=\phi^d x$. Now
$f=\phi^{-d}\circ g_1$ satisfies $f^*\alpha=\mu_1\alpha$ and
\[
      f^*\bigl(\alpha\wedge(\dd\alpha)^{n-1}\bigr)
                =\mu_1^n\,\alpha\wedge(\dd\alpha)^{n-1}.
\]
Since $\mu_1>0$, the observation gives $f=\mathrm{id}$. Thus
$g_1=\phi^d$ and its lift preserves the radius. This proves the
first assertion without a cost bound.

For the cost write
\[
        Q_t(y)=\frac{\alpha_{g_t y}(\partial_t g_t y)}{\mu_t(y)}.
\]
Here $y$ denotes the initial second angular coordinate. By
Cartan's formula the primitive evaluated on the velocity field
generates the lift. On the moving point this Hamiltonian has
value $rQ_t(y)$, up to a function of time. The
projection of $K_h$ to the second factor is the entire band,
since even one time face projects onto it. Thus
\begin{equation}\label{eq:split}
       E=\int_0^1\osc_{[a,b]\times Y}(rQ_t(y))\,\dd t,\qquad
       w\int_0^1\max_Y|Q_t|\,\dd t\le E .
\end{equation}
The inequality follows by subtracting the values at the two
radii for each fixed $y$.

For the forward implication we adapt the Reeb path shortening
in Shelukhin's proof of the chord conjecture
\cite[Theorem~14 and \S2.1]{ShelukhinChord}. Let $\psi_t$ be a
positive loop with Eulerian Hamiltonian
$k_t=\alpha(\dot\psi_t\circ\psi_t^{-1})$ and
$0<m\le k_t\le M$. Choose $d=M$ and set
$g_t=\psi_t^{-1}\circ\phi^{Mt}$. Differentiating
$\psi_t g_t y=\phi^{Mt}y$ and applying $\alpha$ gives
\[
                     Q_t(y)=M-k_t(\phi^{Mt}y).
\]
Indeed the conformal multiplier of $\psi_t$ at $g_t y$ is
$1/\mu_t(y)$. Hence $E\le b(M-m)$. Take $a/b<m/M$ so that
$b(M-m)<wM$, then choose $0<h<M$ with $wh\ge b(M-m)$.
Since $g_1=\phi^M$, the endpoint has the required shift for
every label. The construction uses no orbit of $\alpha$.

Conversely the first assertion gives $g_1=\phi^d$. The contact
Hamiltonian of $g_t^{-1}$ at $y$ is $-Q_t(y)$ by differentiating
$g_t^{-1}g_t=\mathrm{id}$, as in \cite[Lemma~2.1]{AFMSystolic}.
Thus \eqref{eq:split} bounds the contact Hofer length
\cite{Shelukhin} of this path to $\phi^{-d}$ by
\[
                 \int_0^1\max_Y |Q_t|\,\dd t\le E/w\le h<d .
\]
This is the shortening criterion for a positive loop on the
contactomorphism group due to Hedicke \cite{Hedicke}, as
recalled in \cite[\S2.2, p.~9]{HS}. The universal cover version
\cite[Theorem~2.2]{HS} uses a specified path class to obtain a
contractible positive loop. We impose no such requirement.

For completeness, reparametrize $g_t$ smoothly to be stationary
near both endpoints, preserving the integral. Choose $D$ with
$D(0)=0$, $D(1)=d$ and $D'(t)>\max_Y |Q_t|$, with $D'$ a common
positive constant $\kappa$ near both endpoints. Indeed, approximate
the maximum smoothly from above, keeping the approximation constant
near the endpoints and its integral below $d$. Add a constant to
make up the remaining integral. Then $\phi^{D(t)}\circ g_t^{-1}$
is generated at $x$ by
\[
                  D'(t)-Q_t(\phi^{-D(t)}x)>0 .
\]
It equals $\phi^{\kappa t}$ near zero and $\phi^{\kappa(t-1)}$
near one, hence is a smooth positive loop.
\end{proof}

For example, a Boothby--Wang circle action \cite{BW} provides the
loop even when $\alpha$ is an arbitrary positive multiple of the
connection form. The restriction to split motions is essential to
the argument. It identifies the eligible inputs with a level set
of the Jacobian of a single diffeomorphism. Problem~\ref{prob:open}
also allows motions coupling the two factors.

\subsection{A contractible orbit by finite covers}
For the displacement alternative one can sometimes specify
the homotopy class even when the four faces have already met
themselves. Recall that a group is residually finite if each
nonidentity element has nonidentity image in some finite quotient.

\begin{proposition}\label{prop:cover}
Suppose $\pi_1(Y)$ is residually finite. A motion displacing
$K_h$ at cost $E\le wh$, for any $h>0$, implies
\begin{equation}\label{eq:cover}
   \Sc(\alpha)\le h \qquad\text{or}\qquad
                   h<\Sc(\alpha)<E/\rmin .
\end{equation}
If $\xi$ admits a hypertight form, then $\Sc(\alpha)\le h$.
\end{proposition}
\begin{proof}
Suppose $\Sc(\alpha)>h$. Only finitely many free homotopy
classes are represented by traversals of period at most $h$.
Indeed the pairs $(y,T)$ with $0<T\le h$ and $\phi^T y=y$
form a compact set by the uniform lower bound on periods.
The associated loops $t\mapsto\phi^{Tt}y$, $0\le t\le1$, vary
continuously in the uniform topology and free homotopy class
is locally constant. This argument includes all iterates in the
window and does not require isolated orbits.

Choose a representative in $\pi_1(Y)$ of each of these nonidentity
conjugacy classes. Intersect the kernels of finite quotients
detecting the representatives. The resulting finite-index
normal subgroup misses every conjugate of every representative.
In the corresponding connected cover $\pi:\widetilde Y\to Y$,
the pullback $\widetilde\alpha=\pi^*\alpha$ therefore has
$S_{\widetilde\alpha}>h$. Furthermore
$\Sc(\widetilde\alpha)=\Sc(\alpha)$, since a contracting disk
lifts and a lifted contraction projects.

Use this cover in both cone factors. The four faces upstairs
project onto $K_h$ even when the latter has overlapping sheets.
Lift the motion on the preimage of its domain by path lifting
from the inclusion. The maps remain embeddings by injectivity
downstairs and uniqueness of reversed path lifting. The lifted
Hamiltonian has the same oscillation on the moving faces,
and the minimum radius is unchanged. Displacement lifts, so
Theorem~\ref{th:edges} upstairs forces the second alternative in
\eqref{eq:cover}. A hypertight reference form pulls back to a
hypertight form, which rules out that displacement.
\end{proof}

\begin{example}\label{ex:flat}
On $Y=S^*\T^n$ for the flat metric on $\T^n=\R^n/\Z^n$, $n\ge2$,
take $\alpha=p\cdot\dd q$. The flow is $(q,p)\mapsto(q+sp,p)$
with $|p|=1$. Thus $S_\alpha=1$ but $\Sc(\alpha)=+\infty$,
since every closed traversal has nonzero winding in the base.
The fundamental group of $\T^n\times S^{n-1}$ is free abelian.
Consequently every motion displacing $K_h$ costs strictly more
than $wh$ at \emph{every} height. Here one can simply use the
cosphere of $\R^n/N\Z^n$ for any integer $N>h$.

For an arbitrary positive multiple of the flat form the same
reference and Proposition~\ref{prop:cover} imply that displacement
within budget forces a \emph{contractible} period at most $h$.
For comparison, Weber's theorem \cite[Theorem~C]{Weber} gives
closed characteristics for radial graphs in nontrivial projected
free homotopy classes. The argument of \cite[\S8]{Five} in
dimension five needed to extend a boundary cover across the
chosen fillings. Every cover extends over an open cone.
\end{example}

\subsection{The two signs of a small error}
The Hamiltonian $\kappa r_1$ acts only on the second factor
and translates its point by Reeb time $\kappa$ at time one,
since $\iota_R\dd(r\alpha)=-\dd r$. Its cost on $K_h$ is
$w|\kappa|$. This gives two tests of the strict sign in
\eqref{eq:strip}.

On any closed contact manifold choose $d$ so small that
$2d<S_\alpha$. Let $h_k\uparrow d$ and use $H_k=h_kr_1$
on the second factor. The motion costs $wh_k$ and carries the
initial time face onto the final one. All labels are eligible,
and for large $k$,
\[
                  \ell(v,z)=\varepsilon_k=d-h_k .
\]
Take $w\le a$, so that $E_k/r_{*,k}\le h_k$.
The weak version of \eqref{eq:strip} holds everywhere on the
strip, which here consists of the initial face. Yet the bound
$S_\alpha\le2d$ is false. The putative times tend to zero.

For the opposite sign use the sphere of Example~\ref{ex:depth}
with its form $\eta$, now prescribed, and fix $d=\pi$. Take
$h_k=\pi-\epsilon_k$ with $0<\epsilon_k<\pi$ and $\epsilon_k\downarrow0$.
Use $H_k=-h_k r_1$. The cost is again $wh_k$. Now
$z=\phi^{d+h_k}v=\phi^{-\epsilon_k}v$. For all large $k$, on
every label $\dist_g(v,z)=\epsilon_k$ and
$\ell(v,z)=-\epsilon_k$. The strip condition holds
(see Figure~\ref{fig:errors}).
An input on the final face has $s=c+h_k$ and reaches the
initial face at $s'=c$. Here the shift is approximate. The forward times
$T_k=d+h_k$ satisfy $\phi^{T_k}v=z$ and converge to the period
$2\pi=S_\eta$. Compare the normalization in \cite[\S7]{Five}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \foreach \p/\v/\zz/\txt in {0/1.72/3.48/{initial to final},
                              6.35/9.83/8.07/{final to initial}}{
  \draw[->] (\p,0)--++(5.2,0) node[right] {$t$};
  \draw[thick,->] (\v,.38)--(\zz,.38);
  \fill (\v,0) circle (1.5pt) node[below=2pt] {$v$};
  \draw[fill=white] (\zz,0) circle (1.7pt) node[below=2pt] {$z$};
  \node at (\p+2.6,-.98) {\txt};
 }
 \node at (2.6,.78) {$\ell=d-h_k$};
 \node at (8.95,.78) {$\ell=-(d-h_k)$};
\end{tikzpicture}
\caption{The same endpoint distance in two local Reeb coordinates,
oriented by increasing time. On the left the positive error
accounts for all the elapsed time. On the right the short arc
from $v$ to $z$ runs backwards, while the forward time tends
to a full period.}
\label{fig:errors}
\end{figure}

\subsection{Approximate shifts on eligible labels}\label{sec:circle}
In Proposition~\ref{prop:loop} the endpoint was determined by
an exact shift on a single time face. Does vanishing error on
\emph{all} eligible labels force the full endpoint to converge
uniformly to $\phi^d$? Even under the hypotheses of
Theorem~\ref{th:shift}, the circle gives a negative answer.

\begin{example}\label{ex:circle}
On $Y=\R/\Z$ take $\alpha=\dd x$, the metric $\dd x^2$ and
$d=1$. For $0<e<1/2$ tending to zero put $p=\cos(\pi e/2)$ and
\[
 U(x)=\frac{\arcsin p+\arg(1-p\exp(-2\pi i x))}{\pi}.
\]
The argument is smooth since the real part is positive. The
circle of radius $p$ about $1$ subtends angles between
$-\arcsin p$ and $\arcsin p$. Thus the range of $U$ is
$[0,1-e]$. Differentiation gives
\[
            1+U'(x)=\frac{1-p^2}{|1-p\exp(-2\pi i x)|^2}>0 .
\]
Thus $U'$ vanishes exactly where $\cos(2\pi x)=p$, at the
maximum $x=e/4$ and the minimum $x=1-e/4$ modulo one.

Set $g_t=(\mathrm{id}+tU)^{-1}$ on the circle. These are smooth
contactomorphisms since $1+tU'>0$ for $0\le t\le1$.
For $x=g_t(y)$, differentiating $y=x+tU(x)$ in $y$ and $t$
gives
\[
           \mu_t(y)=\frac{1}{1+tU'(x)},\qquad Q_t(y)=-U(x).
\]
Use the split motion with $[a,b]=[e/4,1]$ and $h=1-e/2$.
By \eqref{eq:split} its cost satisfies
\[
           E=1-e,\qquad wh-E=e/4+e^2/8>0 .
\]

At time one write $x=g_1(y)$ for the actual second output, with
$y$ the initial second point. The output radii are $r$ and
$r(1+U'(x))$. Eligibility therefore tests exactly the two extrema
of $U$. The desired second output is $z=y+1=x+U(x)$ modulo one.
At the extrema the signed errors $\ell(x,z)$ are $0$ and $-e$,
so $\varepsilon=e\to0$. The strip in \eqref{eq:strip} has width
$e/2$ and the right hand side is at least $e/2$. Both errors
satisfy the strict inequality.

Since $U$ takes the value $1/2$ (Figure~\ref{fig:circle}),
at every stage
\[
        \sup_{y\in Y}\dist_g(g_1(y),\phi^d y)=1/2 .
\]
The same example works with fixed $d=2$, $h=3/2$ and band
$[1/4,1]$. Then $wh=9/8$ and the strip is empty. In both
families the minimum trace radius tends to zero, since
$1+U'(1/2)=(1-p)/(1+p)$.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[x=6.7cm,y=3.45cm]
  \draw[->] (0,0)--(1.075,0) node[right] {$x$};
  \draw[->] (0,0)--(0,.94) node[left] {$U$};
  \draw[dashed,black!55] (0,.5)--(1,.5);
  \draw[dotted] (.0625,0)--(.0625,.75)--(0,.75);
  \foreach \y/\val in {0/0,.5/{1/2},.75/{3/4}}{
   \draw (0,\y)--(-.012,\y) node[left] {$\val$};}
  \draw (1,0)--(1,-.025) node[below] {$1$};
  \draw[thick,domain=0:1,samples=161,variable=\x]
       plot (\x,{(67.5+atan2(.92387953*sin(360*\x),1-.92387953*cos(360*\x)))/180});
  \fill (.0625,.75) circle[radius=2pt];
  \fill (.9375,0) circle[radius=2pt];
  \draw[->] (.35,.87) node[right] {eligible} -- (.08,.762);
  \draw[->] (.678,.25) node[above] {eligible} -- (.927,.03);
 \end{scope}
 \begin{scope}[shift={(10.25,1.46)}]
  \draw (0,0) circle (1.24);
  \draw[dashed,black!55] (-1.24,0)--(1.24,0);
  \draw[thick,->] (1.24,0) arc[start angle=0,end angle=-86,radius=1.24];
  \fill (1.24,0) circle[radius=2pt] node[right] {$0$};
  \fill (0,-1.24) circle[radius=2pt] node[below] {$3/4$};
  \draw[fill=white] (-1.24,0) circle[radius=2pt] node[left] {$1/2$};
  \node at (0.0,.51) {$U\bmod 1$};
  \node at (1.45,-.94) {$-1/4$};
 \end{scope}
\end{tikzpicture}
\caption{Example~\ref{ex:circle} with $e=1/4$. The two eligible
outputs occur at the extrema of $U$. Their values modulo one give
signed errors $0$ and $-1/4$. The graph also crosses $U=1/2$,
where the error is maximal and the radii differ.}
\label{fig:circle}
\end{figure}

The circle example concerns only the passage from eligible labels
to the whole endpoint. It uses a known periodic flow.
Proposition~\ref{prop:loop} requires only a positive contact loop,
which may have a different generator from the prescribed Reeb
flow. It remains to find suitable motions when neither input is
available. The bound on disk depth supplies the intersection
under hypothetical aperiodicity. Selecting a motion that records
positive elapsed time is the remaining problem.

\section*{AI usage}\label{sec:ai}
OpenAI Codex agents participated in the mathematical investigation
and drafted the text, proofs, figures and bibliography. The
researcher directing the project chose to present the universal
reduction in a separate preprint and selected
the earlier paper \cite{Five} as a model. The draft draws on
the project's earlier calculation for two open symplectizations.
The AI work included extending the estimate to compact
Lagrangians, choosing auxiliary contact forms separately in the
two factors and developing the finite-cover argument for
residually finite fundamental groups.

Separate AI readings examined the coarea and short-loop estimates,
the signs of the two projections, graph compactness and the local
finite-dimensional perturbation. An adversarial AI review led to
the test on one time face in Proposition~\ref{prop:loop} and the
example on the circle. The literature discussion uses records
from the preceding manuscript, project reading notes and selected
primary texts. The citations have not all been independently
checked against their published versions. Independent human
mathematical review is pending, in particular for
Sections~\ref{sec:depth} and~\ref{sec:disk} and the results on
split motions.
Problem~\ref{prob:open} remains open.

\Needspace{10\baselineskip}

\end{document}